\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in,headheight=14pt]{geometry}
\usepackage{microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,pdfauthor={huimin zheng},pdftitle={The leading constant in the large sieve for prime moduli}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathcal P}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}

\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ph}{\varphi}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\dist}[1]{\lVert #1\rVert_{\T}}

\title{\bfseries The leading constant in the large sieve\\ for prime moduli}
\author{huimin zheng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $\Delta(N,Q)$ denote the best squared norm in the additive large sieve
for prime denominators up to $Q$, and put $M=N/Q$. As $M\to\infty$ we prove
\[
 \Delta(N,Q)\sim \e^\gamma\frac{Q^2}{\log Q}\log\log M
\]
for $M\le(\log Q)^A$ with any fixed $A$. With the generalized Riemann
hypothesis for Dirichlet $L$-functions as input, this holds for
$M=o(\sqrt Q\log\log M/\log Q)$. We give a quantitative comparison
with $\max_{r\le M}r/\ph(r)$. In the full range $M\le Q^{1-\eps}$
we identify the upper limiting constants with the maximal relative
density of primes in short arithmetic progressions. In particular, the
asymptotic throughout this range for every fixed $\eps>0$ is equivalent
to a uniform one-sided prime number theorem for progressions with a
fixed power of the endpoint as a lower bound on their number of terms.
The results also hold for primitive multiplicative characters and for
tests by a single exponential.
\end{abstract}

\section{Introduction and statements}
Let $Q$ be real and $N$ a positive integer. Write $e(x)=\exp(2\pi i x)$,
$\T=\R/\Z$, and put
\[
 F(x)=\sum_{n=1}^N a_n e(nx),\qquad
 \norm{a}_2^2=\sum_{n=1}^N|a_n|^2 .
\]
The letter $p$ always denotes a prime. For $\PP$ either the primes up to
$Q$ or those in $(Q/2,Q]$, define
\[
 \A_{\PP}(a)=\sum_{p\in\PP}\sum_{s=1}^{p-1}|F(s/p)|^2,\qquad
 \C_{\PP}(a)=\sum_{p\in\PP}\sum_{\chi\bmod p}^{*}
               \left|\sum_{n=1}^N a_n\chi(n)\right|^2 ,
\]
where the star denotes primitive characters.
Write $\Delta(N,Q)$ for the supremum of $\A_{\{p\le Q\}}(a)/\norm a_2^2$
over nonzero complex vectors. Write $\D(N,Q)$ for any of the variants
obtained by choosing either form, either prime set, and any of the
following three test classes. We allow all nonzero vectors, all vectors with $|a_n|=1$,
or the vectors $a_n=e(-n\alpha)$ with $\alpha\in\T$.
The same $\alpha$ is used at every prime.

Wolke \cite{W71,W72} obtained an upper bound involving a double
logarithm. Iwaniec \cite[p.~2338]{Iw} asked whether this factor could
be dispensed with for general coefficients and proved a result for
coefficients supported on integers free of small prime factors.
Baier \cite{Ba} treated prime moduli in a more general framework for
sparse moduli. For related estimates when $N\le Q^{1+o(1)}$ see
Balog, Rivat and S\'ark\"ozy \cite{BRS} as discussed by Jin and
Xu \cite[following Theorem 2.2]{JX}. Two recent works are especially relevant here.
A public draft by Nozero Day \cite{ND} uses a primorial and a residue
class to give a lower bound with coefficient $2\e^\gamma/\pi^2$
in the normalization below for $M\to\infty$ and
$N\le Q^2/(4\log Q)$. Pineda Montoya \cite[Theorem D]{PM}
determined the order of $\Delta(N,Q)$ for $Q\le N\le Q^{2-\eps}$.
In particular, the necessity of the double logarithm at fixed positive
powers of $Q$ is known. We study its precise coefficient.

Throughout the paper $Q\to\infty$ and $M=N/Q\to\infty$. We use natural
logarithms and the notation
\[
 B=\frac{Q^2}{\log Q},\qquad L=\log M,\qquad W=\log L,\qquad
 g(r)=\frac r{\ph(r)},\qquad G(u)=\max_{1\le r\le u}g(r).
\]
The maximum is over integers. The constant $\gamma$ is Euler's constant.
By GRH we mean the Riemann hypothesis for $\zeta$ and the generalized
Riemann hypothesis for primitive Dirichlet $L$-functions. We specify
where this input enters, independently of the status of the recent
formal proofs \cite{OAI,MIT}.

\begin{theorem}\label{th:main}
Fix $0<\eps<1$ and suppose $M\le Q^{1-\eps}$. For every $\D$ as above,
\begin{equation}\label{low}
 \frac{\D(N,Q)}B\ \ge\ G(M)-O_\eps(W/L).
\end{equation}
For each fixed $A>0$, when $M\le(\log Q)^A$ we have
\begin{equation}\label{sw}
 \frac{\D(N,Q)}B=G(M)+O_A(W/L).
\end{equation}
With GRH as input we have, throughout $M\le Q^{1-\eps}$,
\begin{equation}\label{up}
 \frac{\D(N,Q)}B\ \le\ G(M)+O_\eps\left(\frac W L+
                            \frac{M\log Q}{\sqrt Q}\right).
\end{equation}
In particular, $\D(N,Q)\sim \e^\gamma BW$ in the range of
\eqref{sw}, and with GRH whenever $M=o(\sqrt Q\,W/\log Q)$.
\end{theorem}

The comparison with $G(M)$ retains information lost by replacing
$G(M)$ by $\e^\gamma W$. We record one consequence in
Section~\ref{sec:nicolas}. Our next result describes exactly what is
needed for the leading constant at larger powers of $Q$.

For $0\le\theta<1$ let $\mathfrak L_\theta(\D)$ be the supremum of
\[
 \limsup\frac{\D(N,Q)}{B W}
 \quad\text{over sequences with}\quad
 Q,M\to\infty,\qquad \frac{\log M}{\log Q}\to\theta .
\]
Let $\pi(x;r,b)$ count primes up to $x$ congruent to $b\bmod r$.
Define $K_\theta$ as the supremum of
\begin{equation}\label{density}
 \limsup \frac{\ph(r)\log x}{Y}
          \big(\pi(x;r,b)-\pi(x-Y;r,b)\big)
\end{equation}
over sequences with $x\to\infty$, $r\in\N$, $(b,r)=1$,
$0<Y=o(x)$ and
\[
                  \frac{\log(rx/Y)}{\log x}\longrightarrow\theta .
\]
In particular $Y/r=x^{1-\theta+o(1)}$.
The Brun--Titchmarsh inequality \cite{MV} gives $K_\theta\le2/(1-\theta)$.
Also $K_\theta\ge1$, by taking $r=1$ and the densest of
$\lceil X^\theta\log X\rceil$ equal subintervals of $(X,2X]$ and applying
the prime number theorem.

\begin{theorem}\label{th:transfer}
For every $0\le\theta<1$ and each of the test classes, forms and prime
sets specified above,
\[
                    \mathfrak L_\theta(\D)=\e^\gamma K_\theta .
\]
This identity does not require GRH.
\end{theorem}

\begin{corollary}\label{cor:equiv}
For any one of the choices of $\D$, the following statements are equivalent.
\begin{enumerate}
\item For every fixed $0<\eps<1$, $\D(N,Q)\sim \e^\gamma BW$
as $M\to\infty$ with $M\le Q^{1-\eps}$.
\item For every fixed $0<\delta<1$, uniformly for $(b,r)=1$ and
$r x^\delta\le Y\le x/\log x$,
\[
 \pi(x;r,b)-\pi(x-Y;r,b)
       \le (1+o_\delta(1))\frac Y{\ph(r)\log x}.
\]
\end{enumerate}
\end{corollary}

In the second assertion the modulus may be $1$. We do not prove this
assertion. In the reverse direction of Theorem~\ref{th:transfer}, an
individual dense progression can be detected even if its modulus has
very few small prime factors. We enlarge that modulus by a primorial
of subpower size. The resulting loss in the number of primes is
compensated by a gain in the width of the sampling interval.
In the forward direction a change of variables with its full Jacobian
preserves the leading constant. For \eqref{up} a smooth cutoff at $Q$
would appear to enlarge that constant. We recover the excess by using
the deficit in the density a short distance away from its maximum.

\section{Preliminaries and a lower bound}

For each $p$ let $A_j=\sum_{n\equiv j\bmod p} a_n$ and
$d_p=(p-1)^{-1}\sum_{j\ne0} A_j$. Denote the two summands indexed by $p$
in the forms by $\A_p,\C_p$. Orthogonality gives
\begin{equation}\label{orth}
 \C_p=(p-1)\sum_{j\ne0}|A_j-d_p|^2,\qquad
 \A_p=\frac p{p-1}\C_p+(p-1)|A_0-d_p|^2 .
\end{equation}
Also $|F(s/p)-A_0+d_p|^2\le\C_p$ when $p\nmid s$, by Cauchy's
inequality applied to the $p-1$ nonzero classes. Consequently, for
$|a_n|=1$,
\begin{equation}\label{onepoint}
         \C_p/N\ \ge\ |F(s/p)|^2/N-O(N/p),
\end{equation}
since $|A_0|+|d_p|\ll N/p$. It will suffice to prove upper bounds
for the full additive form and lower bounds for single exponentials
in the multiplicative form on $(Q/2,Q]$.

Write $P(u)$ for the largest product of consecutive primes starting
with $2$ that is at most $u$, including the empty product.
Replacing distinct prime divisors by the same number of smallest
primes shows that $G(u)=g(P(u))$. For every fixed $C>0$ we have
\begin{equation}\label{product}
 G(M)\sim \e^\gamma W,\qquad
 G(u)=G(M)+O_C(W/L)\quad(ML^{-C}\le u\le ML^C).
\end{equation}
In fact if $p_k$ is the last prime of $P(u)$, then
$\vartheta(p_k)\le\log u<\vartheta(p_{k+1})$, with
$\vartheta(z)=\sum_{p\le z}\log p$. The prime number theorem gives
$p_k\sim L$ uniformly here. The interval of possible logarithms
of $u$ has length $2CW$, and the successive primorial logarithms
are spaced by $(1+o(1))W$. Thus at most $O_C(1)$ terminal factors,
each $1+O(1/L)$ in the product for $g$, can change.
Mertens' product theorem gives the first assertion.

\begin{proof}[Proof of \eqref{low}]
Take $r=P(M/L^8)$, $\delta=L^{-2}$ and
\[
 J=[1/(rQ),\,1/(r(1-\delta)Q)].
\]
For each reduced residue $b\bmod r$ with $1\le b<r$ test the vector
$a_n=e(-n(b/r+\alpha))$ and average over $\alpha\in J$.
Each prime in
\[
                  (1-\delta+\delta^2)Q<p\le(1-\delta^2)Q
\]
has exactly one such $b$ with $bp\equiv-1\bmod r$, since $p>r$
for large $Q$. For that $b$, $s=(bp+1)/r$ satisfies $1\le s<p$ and
$s/p=b/r+1/(rp)$. The point $1/(rp)$ is at distance at least
$\delta^2/(rQ)$ from both endpoints of $J$. Put
\[
 \Phi_N(x)=N^{-1}\left|\sum_{n=1}^N e(nx)\right|^2 .
\]
It has integral $1$ on $\T$ and its mass on $\dist{x}>v$ is
$O(1/(Nv))$ for $0<v\le1/2$, by the geometric sum formula.
Integrating \eqref{onepoint} on $J$ now gives, for the selected $b$,
\[
 \int_J\C_p(a)/N\dd\alpha\ \ge\
 1-O\left(\frac r{M\delta^2}+\frac{M\delta}{rQ}\right)
 =1-O_\eps(L^{-4}).
\]
The prime number theorem with error $O(x/\log^5 x)$ gives
$(1+O(L^{-2}))\delta Q/\log Q$ primes in this interval, since
$L\le\log Q$. Summing and dividing by $\ph(r)|J|$ yields a single
test vector giving at least $B g(r)(1-O_\eps(L^{-2}))$. Apply
\eqref{product}.
\end{proof}

\section{Sampling near rational points}\label{sec:count}

The reduction to a short progression follows the local counting method
of \cite{Ba,PM}. We give details because we need a coefficient of one
in the change of variables. In this section $M\le Q^{1-\eps}$ for a
fixed $\eps>0$. Write $\mathcal X=\{s/p: p\le Q,\ 1\le s<p\}$ on $\T$.

Let $I$ have length $\ell=\eta/N$, with $L^{-1}\le\eta\le1$.
For its center $\alpha$, choose a reduced fraction $a/r$ with
$r\le\sqrt N$ and $|r\alpha-a|\le N^{-1/2}$, by Dirichlet approximation.
We work on a real lift of the arc, changing the representatives of
the numerators $s$ as needed. Set
\[
 \beta=\alpha-a/r,\qquad D_0=\max(\ell,|\beta|),\qquad
 H=QrD_0,\qquad U=\frac{Q\ell}{rD_0}.
\]
Thus $HU=Q^2\ell$ and $U\ge\eta Q/\sqrt N\ge Q^{\eps/2}/L$.
There are $O(1)$ points with $p\le\sqrt N$ by the spacing of distinct
reduced fractions. For each remaining point the integer $t=rs-ap$
satisfies
\begin{equation}\label{geom}
 0<|t|\le 2H,\quad (t,r)=1,\quad ap\equiv-t\bmod r,\qquad
                 s/p=a/r+t/(rp).
\end{equation}
Indeed $p>r$ excludes $t=0$. The congruence specifies one invertible
class, with the usual trivial interpretation if $r=1$.
For fixed $t$ the primes lie in a single interval of length at most
$rU$. This follows from $|t-rp\beta|\le rQ\ell/2$ for $|\beta|>\ell$,
and from $rU=Q$ otherwise.

\begin{lemma}\label{lem:far}
There is a uniform bound $\#(\mathcal X\cap I)\ll_\eps \ell BW$.
Moreover, for every $\delta>0$ there is $D=D(\delta,\eps)\ge10$ such that
for all sufficiently large $Q,M$ one has
\[
           H>D\quad\Longrightarrow\quad
           \#(\mathcal X\cap I)\le\delta\ell BW.
\]
\end{lemma}
\begin{proof}
Enlarge each nonempty interval from \eqref{geom} to length $rU$
before applying Brun--Titchmarsh. The bound per $t$ is
$\ll_\eps g(r)U/\log Q$, since $\log U\gg_\eps\log Q$.
Endpoint errors and the $O(1)$ small denominators are harmless as
$\ell B\to\infty$. If $H\ge\sqrt r$, inclusion-exclusion gives
$\ll H/g(r)$ shifts. Indeed its error is $O(2^{\omega(r)})$,
where $\omega(r)$ counts distinct prime factors, and
$2^{\omega(r)}g(r)\ll\sqrt r$ by taking the product over primes.
This gives $O_\eps(\ell B)$ points.

Otherwise $r<(M/\eta)^2\le (ML)^2$, so $g(r)\ll W$ by the
primorial argument of \eqref{product}. The bound $4H$ for the number
of shifts now suffices for the first assertion. For the second, fix
$z\ge3$ and sieve the shifts just by the primes $p\mid r$, $p\le z$.
Their number is at most
\[
            4H\prod_{\substack{p\mid r\\p\le z}}(1-1/p)
               +O(2^{\pi(z)}).
\]
The remaining product $\prod_{p\mid r,\,p>z}g(p)$ is
$\ll W/\log z$ for all sufficiently large $M$ depending on $z$.
Indeed the primes up to $L$ give this bound by Mertens' theorem.
There are $O(L/\log L)$ prime factors above $L$, with product of
their $g$-values $1+o(1)$. Thus the ratio to $\ell BW$ is
$\ll_\eps 1/\log z+2^{\pi(z)}/H+o(1)$.
First fix $z$ and then $D$ sufficiently large.
\end{proof}

If $H\le D$ with $D$ fixed, then $r\le DM/\eta$, $1\le|t|\le 2D$,
and $p\ge Q/(2D)$ by \eqref{geom}. For these nonzero integers $t$
let $J_t$ be the interval of real $z\in[Q/(2D),Q]$ for which
$a/r+t/(rz)\in I$. Its length is denoted by $|J_t|$ even when it is
empty. We claim
\begin{equation}\label{jac}
                         \sum_t |J_t|\le rQ^2\ell .
\end{equation}
In fact put $h=Qr|x-a/r|$. For a given $x\in I$ different from $a/r$,
the sign of $t$ is fixed and $1\le |t|\le h$. The absolute inverse
derivative is $rQ^2 |t|/h^2$. Consequently the total length is at most
\[
 rQ^2\int_I d(h)\dd x,\qquad
 d(h)=\frac1{h^2}\sum_{1\le j\le h}j\quad(h>0),\qquad d(0)=0.
\]
We have $d\le1$ everywhere, and $d\le3/4$ on $[2,\infty)$.
This proves \eqref{jac}. Counting both signs at the same $x$ would
lose the sharp constant.

We shall use the following passage from local counts to quadratic forms.
If every arc of length $\ell$ contains at most $\ell V$ points of
$\mathcal X$, then
\begin{equation}\label{cell}
          \sum_{x\in\mathcal X}|F(x)|^2
                      \le V(1+4\pi N\ell)\norm a_2^2 .
\end{equation}
Each value is bounded by the average of $|F|^2$ on the arc centered
at the sample plus the integral of $|(|F|^2)'|$ there.
Sum, use the overlap bound, and apply Parseval and Cauchy's inequality
to $\int_\T |(|F|^2)'|\le4\pi N\norm a_2^2$.

\begin{proof}[Proof of \eqref{sw}]
Take $\eta=1/L$. By Lemma~\ref{lem:far} with $\delta=1/2$ we need
only consider $H\le D$. Here $r\le DML\le(\log Q)^{A+2}$ for large $Q$.
By Siegel--Walfisz \cite[Theorem 10.11]{Ked}, each relevant unit class
in $J_t$ contains at most
\[
 \frac{|J_t|}{\ph(r)\log Q}\left(1+O_D(1/\log Q)\right)
                    +O_{A,D}(Q/(\log Q)^{A+5})
\]
primes, by applying the theorem at the endpoints. The sum of the
errors, including the small denominators, is $o(\ell B/L)$.
By \eqref{jac} and \eqref{product}, the count is at most
$\ell B(G(M)+O_A(W/L))$. This also bounds the counts when $H>D$.
Use \eqref{cell} and \eqref{low}.
\end{proof}

\section{Transfer of the extremal constants}

\begin{proof}[Proof of Theorem~\ref{th:transfer}, upper bound]
Fix a sequence in the definition of $\mathfrak L_\theta$, and choose
$0<\eps<1-\theta$. Take $\eta\in(0,1)$ fixed, so that the preceding
section applies eventually. With $D$ as in Lemma~\ref{lem:far} for
$\delta=1/2$, consider the arcs with $H\le D$.
Cover each nonempty $J_t$ by consecutive intervals of length
\[
                        Y_0=\frac{rQ}{M\log M},
\]
with total length at most $|J_t|+2Y_0$. Each right endpoint $x$
satisfies $x\asymp_D Q$ for large $Q$, as $Y_0/Q\le D/(\eta\log M)$.
Also $\log(rx/Y_0)/\log x\to\theta$. Hence every such interval in the
specified class contributes at most
\[
               (K_\theta+o(1))\frac{Y_0}{\ph(r)\log Q}
\]
primes. This holds uniformly over the arcs and intervals on this
sequence. Otherwise a subsequence of violating intervals would be
admissible in \eqref{density}. The possible extra endpoints cost
$O_D(1)$ per arc if half-open intervals are used.

Since $Y_0/(rQ^2\ell)=1/(\eta\log M)$, \eqref{jac} gives a total count
at most $(K_\theta+o(1))g(r)\ell B+O_D(1)$.
Now $r\le DM/\eta$, so \eqref{product} bounds $g(r)$ above by
$(\e^\gamma+o(1))W$. The remaining arcs satisfy the required bound
by Lemma~\ref{lem:far}. Apply \eqref{cell}, take the upper limit and
then let $\eta$ decrease to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:transfer}, lower bound]
Start with any sequence in \eqref{density}. Denote the count on this
progression by $D_1$ and put
\[
 R=rx/Y,\quad z=\frac{\log R}{(\log\log R)^2},\quad
 r'=\operatorname{lcm}\left(r,\prod_{p\le z}p\right),\qquad R'=r'x/Y .
\]
We have $R\to\infty$ even if $\theta=0$. The prime number theorem and
Mertens' theorem show that
\begin{equation}\label{lift}
 R\le R'\le R^{1+o(1)},\qquad
              g(r')\ge(\e^\gamma-o(1))\log\log R.
\end{equation}
All the primes counted exceed $r'$ eventually, since $r'\le R'=x^{\theta+o(1)}$.
The reduction on unit classes modulo $r'$ to unit classes modulo $r$
is surjective by the Chinese remainder theorem. Choose one lift $b'$
of $b$ containing at least $D_1\ph(r)/\ph(r')$ of these primes.

Choose $1\le a<r'$ with $ab'\equiv-1\bmod r'$. For every prime of
this lift the point $(ap+1)/(r'p)$ is an allowed sample, and these
points all lie in a common interval of width
\[
               w=\frac{Y}{r'x(x-Y)}.
\]
Take $Q=x$, $N=\lfloor xR'\log R'\rfloor$. Then
$\log M/\log Q\to\theta$, $M\to\infty$, and $Nw\sim\log R'\to\infty$.
Extend the interval by $\sqrt{w/N}$ at each end. Test $a_n=e(-n\alpha)$
and integrate over this extended interval of length $(1+o(1))w$.
As in the proof of \eqref{low}, each selected prime gives integral at
least $1-o(1)$ for $\C_p/N$, the error from \eqref{onepoint} being
$O(Nw/x)=o(1)$. The primes exceed $Q/2$ for large $Q$. Thus a single
$\alpha$ gives
\[
 \frac{\D(N,Q)}{BW}\ \ge\
 (1-o(1))\frac{D_1\ph(r)}{\ph(r')w BW}
 \ \ge\ (\e^\gamma-o(1))\frac{D_1\ph(r)\log x}{Y},
\]
using \eqref{lift} and $W\sim\log\log R$. Taking upper limits and
then the supremum proves the claim.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:equiv}]
The first assertion forces $K_\theta=1$ for every $\theta<1$, by
Theorem~\ref{th:transfer}. If the second failed, a sequence violating
it would have a subsequence with $\log(rx/Y)/\log x$ converging to a
point of $[0,1-\delta]$, a contradiction.

Conversely, for a sequence in \eqref{density}, split $(x-Y,x]$ into
$\lceil 2Y\log x/x\rceil$ equal intervals. Each length is at most
$x/(2\log x)$ and at least $Y/(1+2\log x)$, and all right endpoints
are $(1+o(1))x$. Thus the second assertion applies with any fixed
$0<\delta<1-\theta$. Summing gives $K_\theta\le1$.
For any sequence in the first assertion pass to a subsequence where
$\log M/\log Q$ converges, and apply Theorem~\ref{th:transfer} for
the upper bound and \eqref{low} for the lower bound. This applies
to every subsequence, as required.
\end{proof}

\section{A quantitative upper bound under GRH}\label{sec:smooth}

Here $0<\eps<1$ is fixed and $M\le Q^{1-\eps}$.
A point count on intervals of length $o(1/N)$ loses precision in
the error from the explicit formula. Instead we apply that formula
directly to localized pieces of $|F|^2$. The main term then requires
some care near the endpoint $p=Q$.

\subsection{A smooth estimate for one residue class}

\begin{lemma}\label{lem:smooth}
Assume GRH. Fix $0<c<C$ and $C_1>0$. Suppose $1\le Y\le Q$ and
$V\ge0$ is smooth, supported in $[cQ,CQ]$ in an interval of length
at most $C_1Y$, with $|V^{(j)}|\le E Y^{-j}$ for $0\le j\le2$.
Uniformly for $r\le Q$ and $(b,r)=1$,
\[
 \sum_{p\equiv b\bmod r}(\log p)V(p)
 \le \frac1{\ph(r)}\int_0^\infty V(z)\dd z
                        +O_{c,C,C_1}(E\sqrt Q\log Q).
\]
\end{lemma}
\begin{proof}
Insert all prime powers with von Mangoldt weight by positivity.
For the Mellin transform $\widehat V(s)=\int_0^\infty V(z)z^{s-1}\dd z$,
two integrations by parts, together with the trivial bound, give
\[
 |\widehat V(\sigma+it)|
 \ll E Y Q^{\sigma-1}(1+|t|Y/Q)^{-2}
                \qquad(-1/2\le\sigma\le2).
\]
For a primitive character $\chi$ of conductor $q\le Q$, apply the
smooth explicit formula \cite[Lemma 16.1]{Hel} with scale $1$ and
left line $-1/2$. In that lemma the Mellin transform of $zV'(z)$
is $-s\widehat V(s)$ by integration by parts. Equivalently, shift the Mellin integral of
$-(L'/L)(s,\chi)\widehat V(s)$ from $2$ to $-1/2$.
The pole term is $\widehat V(1)$ only for conductor $1$.
The residue at zero, when present, is $O(EY/Q)$.
On the new line the functional equation and absolute convergence at
real part $3/2$ give $|L'/L|\ll\log(2q(2+|t|))$,
so the integral there is $O(EQ^{-1/2}\log Q)$.
By GRH and the unit-interval zero count
\cite[Lemma 10.3]{Ked}, the nontrivial zeros contribute in absolute value
\[
 \ll EY Q^{-1/2}\sum_{j\ge0}
        \frac{\log(2q(2+j))}{(1+jY/Q)^2}
 \ll E\sqrt Q\log Q .
\]
The imprimitive case costs at most $O(E\log^2 Q)$ on deleting powers
of primes dividing $r$. Character orthogonality averages these errors
over the $\ph(r)$ characters, proving the bound.
\end{proof}

\subsection{Localization and two small contributions}

Put $f=|F|^2$ and $K(x)=N(1+N\dist{x})^{-6}$, with $\dist{x}$
the distance to the nearest integer. For $0\le j\le2$,
\begin{equation}\label{kern}
    N^{-2j}|F^{(j)}(x)|^2\ll (K*f)(x).
\end{equation}
Indeed take a fixed smooth compactly supported function equal to one
on $[-1,1]$ and use its values at $n/N$ as multipliers. The kernels
after $j$ differentiations and division by $N^j$ are $O(K)$ by
Poisson summation. Cauchy's inequality gives \eqref{kern}.

Take $D\ge10$ fixed, to be chosen sufficiently large. For each reduced
center $a/r$ modulo one with $r\le DM$, put
\[
 h=Qr\dist{x-a/r},\qquad q_r=\min(1,r/M),\qquad
                T_{a,r}=\{x:h\le3D\}.
\]
These intervals are disjoint for sufficiently large $Q$. The distance
between distinct centers is at least $1/(rr')$, and the sum of their
radii times $rr'$ is at most $3D(r+r')/Q=o(1)$.
The distance between two such intervals is at least $1/(2rr')$,
which is $\gg_D (Q/M)/N$. Define a function $b(x)$ to be $q_r$
where $h\le2$ at such a center, and $1$ elsewhere. For $0<\kappa<1/10$
put
\[
                   \mathcal E=\bigcup_{a,r}\{|h-1|\le\kappa q_r\}.
\]
We claim that for an absolute $C_2$,
\begin{equation}\label{exc}
                \int_{\mathcal E} b f\le C_2\kappa\int_\T b f .
\end{equation}
Each interval $T_{a,r}$ contains at most two exceptional pieces of
total length at most $4\kappa/N$. By \eqref{kern} it suffices to bound
$\int_{\mathcal E} b(x)K(x-u)\dd x$ by $O(\kappa b(u))$.
If $b(u)=1$, sum over the shells $j\le N\dist{x-u}<j+1$.
Each of the two components meets at most one $T_{a,r}$, so the
$j$th bound is $O(\kappa(1+j)^{-6})$.
If $b(u)=r/M<1$, the exceptional pieces of the same center give at most
$4\kappa b(u)$. All other intervals have distance from $u$ at least
$1/(2rDM)$. Their shells therefore cost
$O(\kappa(Dr/Q)^5)=O(\kappa b(u))$ since $DM\le Q$ eventually.
The constants are independent of $D$.

Choose a smooth even function $\psi$ with values in $[0,1]$, equal
to $1$ on $[-2,2]$ and supported on $[-3,3]$. Write
$P_{a,r}(x)=\psi(h/D)$.
Let $\mathcal Y\subset\mathcal X$ be the points where
$1-\sum_{a,r}P_{a,r}$ is positive. Given any $\delta>0$, we can take
$D=D(\delta,\eps)$ so that every interval of length $1/N$ containing
a point of $\mathcal Y$ has at most $\delta BW/N$ samples.
Indeed the approximation of Section~\ref{sec:count} with $\eta=1$
cannot have $H\le D$, since this would imply $r\le DM$ and
$h\le3D/2$ throughout that interval. Apply Lemma~\ref{lem:far}.
It follows that for an absolute $C_3$,
\begin{equation}\label{other}
                \sum_{x\in\mathcal Y}f(x)
                  \le C_3\delta BW\int_\T b f .
\end{equation}
To see this, sum $K(x-u)$ over these samples in the same shells.
When $b(u)=1$ the result is $O(\delta BW)$. When $b(u)=r/M<1$,
all these samples are at distance at least $(2D-2)/(Qr)$ from $u$,
so the bound gains a factor $O((r/M)^5)$. Apply \eqref{kern}.

\subsection{Summing the smooth error once}

It remains to bound $\sum_{a,r}\sum_{x\in\mathcal X}P_{a,r}(x)f(x)$.
For a sample in $T_{a,r}$ write $x=s/p=a/r+t/(rp)$ on the appropriate
lift. When $t=0$, necessarily $p=r$, and the points so obtained
are spaced by at least $(DM)^{-2}\gg 1/N$. They contribute
$O(N)\int_\T f$ by \eqref{cell} applied to this subset.
For $t\ne0$ we have $|t|\le3D$, $p\ge Q/(3D)>r$, and $ap\equiv-t\bmod r$.
We retain only shifts coprime to $r$.

Fix $0<\lambda\le\kappa/10$. Choose a smooth nonnegative cutoff $V_r$
bounded by one, equal to one on $[Q/(3D),Q]$, supported in
$[Q/(4D),(1+\lambda q_r)Q]$, with
$|V_r^{(j)}|\ll_{D,\lambda,j}Y_r^{-j}$, where $Y_r=Qq_r$.
Take a smooth nonnegative partition of unity $(\phi_i)$ on $\T$ on
regularly spaced intervals $I_i$ of length $4/N$ with bounded overlap
and derivatives $O_j(N^j)$. Such a partition follows by normalizing
translates of a fixed smooth bump scaled by $1/N$. Set
\[
           E_i=\sum_{j=0}^2 N^{-2j}\sup_{I_i}|F^{(j)}|^2 .
\]
The kernel $K(x-u)$ is comparable throughout each $I_i$ for fixed $u$.
Thus \eqref{kern} and bounded overlap give
$\sum_i E_i\ll N\int_\T f$.

Apply Lemma~\ref{lem:smooth} with the function
\[
 V(z)=V_r(z)(P_{a,r}\phi_i f)(x(z)),\qquad
                    x(z)=a/r+t/(rz).
\]
Its support lies in an interval of length $O_D(Y_r)$. Intersect the
range of $V_r$ with the preimage of a lift of $I_i$, and use
$|1/x'(z)|\ll_D rQ^2$. Only one lift can meet the image for large $Q$.
Since $Qr\le DN$ and $N|x^{(j)}(z)|\ll_D Y_r^{-j}$ for $j=1,2$
on this support, the derivative bounds hold with $E\ll_{D,\lambda}E_i$.
We majorize the original sum over primes by the log-weighted sum
divided by $\log(Q/(3D))$. Each $I_i$ meets at most one interval
$T_{a,r}$ and only $O_D(1)$ shifts occur there. The total error from
Lemma~\ref{lem:smooth} after division is therefore
\begin{equation}\label{err}
                        O_{D,\lambda}(N\sqrt Q)\int_\T f .
\end{equation}

\subsection{Recovering the cutoff loss}

For the main term sum the partition first. On the support of $V_r$,
$|x(z)-a/r|\le 12D^2/(rQ)<1/2$ for large $Q$, so the change of variables
in \eqref{jac} uses just one real lift. After this change, dropping the
coprimality restriction on $t$ and the lower endpoint for $z$ gives
\begin{equation}\label{main}
 B(1+O_D(1/\log Q))\,G(DM)
        \sum_{a,r}\int_\T P_{a,r}(x)d_r(h)f(x)\dd x ,
\end{equation}
where
\[
 d_r(h)=h^{-2}\sum_{1\le j\le(1+\lambda q_r)h}j\quad(h>0),
                      \qquad d_r(0)=0 .
\]
If the sum has at least two terms, $d_r(h)\le(3/4)(1+\lambda q_r)^2$.
With just one term $d_r(h)=1/h^2$ and $h\ge(1+\lambda q_r)^{-1}$.
Consequently, on the relevant interval $T_{a,r}$,
\[
 d_r(h)\le
 \begin{cases}
 1-\kappa b(x),&x\notin\mathcal E,\\
 1+3\lambda b(x),&x\in\mathcal E.
 \end{cases}
\]
Indeed in the one-term case outside $\mathcal E$ we must have
$1+\kappa q_r<h<2$. The intervals are disjoint and $0\le P_{a,r}\le1$.
Thus by \eqref{exc} the sum of integrals in \eqref{main} is at most
\[
 \int_\T f-\kappa\int_\T b f
             +(\kappa+3\lambda)\int_{\mathcal E} b f
                \le\int_\T f-\frac{\kappa}{2}\int_\T b f ,
\]
on choosing $\kappa$ sufficiently small in terms of $C_2$.
Now choose $\lambda=\kappa/10$ and then choose $\delta>0$ so that
$C_3\delta<\kappa\e^\gamma/4$. Finally choose $D$ as in
\eqref{other}. Since $G(DM)\sim \e^\gamma W$, the negative term absorbs
\eqref{other}. In view of \eqref{err}, Parseval and \eqref{product},
\[
 \frac{\Delta(N,Q)}B\le
 G(M)+O_\eps\left(\frac WL+\frac W{\log Q}
                             +\frac{N\sqrt Q}B\right).
\]
This proves \eqref{up} and completes the proof of Theorem~\ref{th:main}.

\section{The first correction to the leading term}\label{sec:nicolas}

The primorial in Theorem~\ref{th:main} allows the first oscillatory
correction to be read off from a theorem of Nicolas. For a nontrivial
zero $\rho=1/2+i\tau$ of $\zeta$ under RH, put
\[
                Z(x)=\sum_\rho\frac{x^{i\tau}}{\rho(1-\rho)}
\]
where zeros are counted with multiplicity. This converges absolutely,
with $|Z(x)|\le 2+\gamma-\log(4\pi)$ \cite[(1.3)]{Nic}.

\begin{corollary}\label{cor:zeros}
With GRH as input, if $M=o(\sqrt Q/(\log Q\sqrt L))$, then
\[
          \sqrt L\left(\frac{\D(N,Q)}{\e^\gamma B}-W\right)
                            =2+Z(L)+o(1).
\]
In the range $M\le(\log Q)^A$ only RH for $\zeta$ is needed for this
conclusion.
\end{corollary}
\begin{proof}
Write $P(M)=\prod_{p\le p_k}p$. By \eqref{product} and its proof
$\log P(M)=L+O(W)$. Using \cite[Proposition 3.1]{Nic} at $x=p_k$ gives
\[
 \sqrt{\log P(M)}
 \left(\frac{G(M)}{\e^\gamma}-\log\log P(M)\right)
                       =2+Z(p_k)+O(1/\log p_k).
\]
Since $p_k\sim L$ and $u\mapsto Z(\exp u)$ is uniformly continuous by
absolute uniform convergence, $Z(p_k)=Z(L)+o(1)$.
Also $\log\log P(M)=W+O(W/L)$.
The conclusion follows from Theorem~\ref{th:main}, as $W/\sqrt L=o(1)$.
\end{proof}

\section*{Provenance}
The contributor directed the investigation. OpenAI Codex and its parallel
agents developed the mathematical arguments, wrote the manuscript,
checked the proofs and searched the literature.
No human verification of the proofs is claimed.
The results in this paper have not been formally verified.

\end{document}